\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\R}{\mathbb{R}}

\title{The Gvozdenovi\'c--Laurent neighborhood bound\\
for the stability number}
\author{%
  Chenghua Liu, Boning Meng\\[0.25em]
  \small Renormalization Group\enspace\textperiodcentered\enspace
    \href{https://r13n.group/}{r13n.group}\\
  \small Correspondence:
    \href{mailto:renormalization@r13n.group}{renormalization@r13n.group}%
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove the neighborhood bound conjectured by Gvozdenovi\'c and Laurent
for the copositive sum-of-squares hierarchy for the stability number.
One way to bound the size of a stable set is to fix \(r\) of its vertices
in all possible ways and use the level-zero relaxation to bound how many
more vertices can be added in each case. We prove that level \(r\) of
the hierarchy on the original graph already certifies the upper bound
obtained by combining all these cases. To combine the local certificates,
we view the chosen stable sets as cliques in the complement and take a
weighted sum over their vertex orderings. A vertex-deletion identity
then lets us reduce the clique size one step at a time while preserving
a sum-of-squares certificate. The resulting certificate belongs to the
smaller cone of Pe\~na, Vera, and Zuluaga. As a consequence, if a graph has
stability number \(\alpha\ge 2\) and no single edge deletion increases
\(\alpha\), then level \(\alpha-2\) is exact, one level earlier than
the general guarantee.
\end{abstract}

\section{Introduction}

A \emph{stable set} (or \emph{independent set}) in a finite simple graph
\(G\) is a set of pairwise nonadjacent vertices. The maximum size of
such a set is the \emph{stability number} (or \emph{independence number})
\(\alpha(G)\). Let \(\cS_r(G)\) be the stable sets of size \(r\).
Once \(S\in\cS_r(G)\) is chosen, the vertices available to extend it
induce \(G-N_G[S]\), where the closed neighborhood \(N_G[S]\) consists of \(S\) and its
neighbors. Any stable set in this graph can be adjoined to \(S\),
and every maximum stable set of \(G\) arises this way for some \(S\).
Thus
\[
  \alpha(G)=r+\max_{S\in\cS_r(G)}\alpha(G-N_G[S])
  \qquad (1\le r\le\alpha(G)).
\]
If \(u_S\) is an upper bound on \(\alpha(G-N_G[S])\) for each
\(S\in\cS_r(G)\), then \(r+\max_{S\in\cS_r(G)}u_S\) is an upper
bound on \(\alpha(G)\).

To certify an upper bound \(t\) on \(\alpha(H)\) for a nonempty graph
\(H\), give each vertex a nonnegative real variable \(x_v\) and set
\(s_H=\sum_{v\in V(H)}x_v\) and \(Q_H=x^{\mathsf T}(I+A_H)x\),
where \(A_H\) is the adjacency matrix. For a stable set \(T\), take
\(x\) to be its indicator vector, with \(x_v=1\) for \(v\in T\) and
\(x_v=0\) otherwise. Then \(s_H=Q_H=|T|\), since no edge has both
endpoints in \(T\). Thus \(tQ_H-s_H^2\) takes the value
\(|T|(t-|T|)\). If this quadratic is nonnegative for all \(x\ge0\),
then \(t\ge\alpha(H)\). The matrix of this quadratic is \(t(I+A_H)-J\),
where \(J\) is the all-ones matrix. Nonnegativity on \(x\ge0\) means
that the matrix belongs to the \emph{copositive cone}, the set of
symmetric matrices \(M\) satisfying \(x^{\mathsf T}Mx\ge0\) for all \(x\ge0\).

To certify this nonnegativity, de Klerk and Pasechnik
\cite{deKlerkPasechnik} introduced a hierarchy of sum-of-squares tests.
Fix \(t\) and write \(F_t=tQ_H-s_H^2\). Throughout, a polynomial in
\(x\) is called \emph{SOS} if substituting \(x_v=z_v^2\) makes it a
sum of squares of real polynomials in \(z\). This substitution ranges
over all \(x\ge0\). Level zero tests \(F_t\) for an SOS decomposition,
and level one tests \(s_H F_t\). Since \(s_H>0\) for nonzero \(x\ge0\),
either decomposition certifies \(t\ge\alpha(H)\). A level-zero
decomposition \(F_t=\sum_i q_i^2\) gives a level-one decomposition
\(s_H F_t=\sum_{v,i}(z_vq_i)^2\) after substitution. At level one the
polynomials being squared can be arbitrary cubic forms in \(z\).
This freedom can certify smaller values of \(t\).

At each integer level \(r\ge0\) the multiplier is \(s_H^r\). Searching for an SOS
decomposition is a semidefinite feasibility problem, and minimizing
over the values of \(t\) certified at this level gives the bound
\begin{equation}\label{eq:hierarchy}
  \vartheta^{(r)}(H)
  =\min\{t\in\R: s_H^r(tQ_H-s_H^2)\text{ is SOS}\}.
\end{equation}
Every feasible \(t\) is an upper bound on \(\alpha(H)\), so taking the
minimum in \eqref{eq:hierarchy} gives \(\vartheta^{(r)}(H)\ge\alpha(H)\).
These upper bounds are nonincreasing in \(r\),
since multiplication by \(s_H\) carries any certificate to the next
level. A level is \emph{exact} when its bound equals \(\alpha(H)\).
For the graph \(\varnothing\) with no vertices, we set
\(\vartheta^{(r)}(\varnothing)=0\).

At level zero one recovers Schrijver's strengthening of the Lov\'asz
theta number \cite{LaurentVargas}. In 2026, Baek and Vargas
\cite[Theorem~2.1]{BaekVargas} proved the de Klerk--Pasechnik conjecture
that level \(\alpha(G)-1\) is exact for every nonempty \(G\).

Return to the stable sets \(S\) of a fixed size \(1\le r\le\alpha(G)\).
Taking \(u_S=\vartheta^{(0)}(G-N_G[S])\) for each \(S\in\cS_r(G)\)
gives the upper bound
\[
  \alpha(G)
  = r+\max_{S\in\cS_r(G)}\alpha(G-N_G[S])
  \le \underbrace{r+\max_{S\in\cS_r(G)}\vartheta^{(0)}(G-N_G[S])}_{t}.
\]
Which level \(j\) on the full graph \(G\) certifies this upper bound
\(t\), in the sense that \(\vartheta^{(j)}(G)\le t\)?

Gvozdenovi\'c and Laurent \cite[Conjecture~2]{GvozdenovicLaurent}
conjectured that level \(j=r\) suffices for every such stable-set
size \(r\). They proved \(\vartheta^{(r)}(G)\le t\) for
\(1\le r\le\min\{6,\alpha(G)-1\}\) and also for \(r=7\) when
\(\alpha(G)=8\) \cite[Theorem~2]{GvozdenovicLaurent}.
The remaining intermediate levels are \(7\le r\le\alpha(G)-2\)
\cite[Remark~2.6]{BaekVargas}.

Both the low-order and terminal proofs give certificates in the cone
\(\mathcal Q_n^{(r)}\) of Pe\~na, Vera, and Zuluaga \cite{PenaVeraZuluaga}.
Here \(M\in\mathcal Q_n^{(r)}\) means that
\((\sum_i x_i)^r x^{\mathsf T}Mx\) is a sum of degree-\(r\) monomials
times squares of linear forms in \(x\), plus a homogeneous polynomial
of degree \(r+2\) with nonnegative coefficients. A related hierarchy
of Vargas, Vera, and Dickinson \cite{VargasVeraDickinson} allows the
multiplier to vary and converges finitely to \(\alpha(G)\).

\begin{theorem}[Gvozdenovi\'c--Laurent neighborhood bound]
\label{thm:main}
For every graph \(G\) and every integer \(1\le r\le \alpha(G)\),
\begin{equation}\label{eq:main}
  \vartheta^{(r)}(G)
  \le r+\max_{S\in\cS_r(G)} \vartheta^{(0)}(G-N_G[S]).
\end{equation}
For \(t\) equal to the right-hand side, \(t(I+A_G)-J\) belongs to
\(\mathcal Q_{|V(G)|}^{(r)}\).
\end{theorem}

For example, deleting a vertex of the five-cycle \(C_5\) and its two
neighbors leaves a single edge \(H\). Here \(Q_H=s_H^2\), so level
zero certifies the upper bound \(1\) on \(\alpha(H)\). With \(r=1\)
the theorem combines these five local certificates into a level-one
certificate for \(\alpha(C_5)\le2\).

The recursion of Baek and Vargas closes at a maximum stable set
because no further vertex can be added. At an intermediate level
\(r\), the maximum in \eqref{eq:main} admits a level-zero certificate
on each \(G-N_G[S]\). We weight each certificate by
\(\prod_{v\in S}x_v\) and sum over all orderings of all such \(S\).
This weighted sum supplies the base case at level \(r\). We then
apply the recursion of Baek and Vargas \cite[Lemma~2.4]{BaekVargas}
with parameter \(t\) to obtain the certificate on \(G\).

In particular, if \(\alpha(G)\ge2\) and deleting any single edge
leaves \(\alpha(G)\) unchanged, then level \(\alpha(G)-2\) is already
exact (Corollary~\ref{cor:acritical}).

\section{Proof of the neighborhood bound}

Every monomial in \(x\) becomes a square under \(x_v=z_v^2\), so
polynomials with nonnegative coefficients in \(x\), including \(s_H\)
and \(Q_H\), are SOS. Closure under sums and products implies that
feasibility in \eqref{eq:hierarchy} persists when \(t\) or \(r\)
increases. For nonempty \(H\), every feasible \(t\) satisfies
\(t\ge\alpha(H)\) by evaluation at the indicator of a maximum stable set.
The value \(t=n=|V(H)|\) is feasible, since \(n\sum_v x_v^2-s_H^2
=\sum_{\{u,v\}\in\binom{V(H)}{2}}(x_u-x_v)^2\) and
\(Q_H-\sum_v x_v^2\) has nonnegative coefficients. The cone of SOS
polynomials in \(z\) of degree at most \(2r+4\) is closed
\cite[Section~3.8]{LaurentSOS}, so the minimum is attained. Thus
\begin{equation}\label{eq:basic}
  \alpha(H)\le \vartheta^{(r+1)}(H)\le \vartheta^{(r)}(H)\le |V(H)|.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First suppose \(1\le r<\alpha(G)\). Set
\[
  a=\max_{S\in\cS_r(G)}\vartheta^{(0)}(G-N_G[S]),
  \qquad t=r+a.
\]
Choosing \(S\) inside a maximum stable set gives \(a\ge\alpha(G)-r>0\).
We will construct a certificate for \(t\) at level \(r\).

Let \(F=\overline G\), \(s=s_G\), and let \(\cC_k\) be the set of
ordered \(k\)-tuples of distinct vertices forming a clique in \(F\),
for \(k\ge1\). For \(C\in\cC_k\), let \(U_C\) be its common
neighborhood in \(F\), and put
\[
  x_C=\prod_{v\in C}x_v,\qquad h_C=\sum_{v\in U_C}x_v,\qquad
  p_k=\sum_{C\in\cC_k}x_C.
\]
In particular, \(p_1=s\) and \(p_2=s^2-Q_G\). Appending one vertex
from \(U_C\) gives each ordered \((k+1)\)-clique exactly once, so
\begin{equation}\label{eq:extend}
  \sum_{C\in\cC_k}x_C h_C=p_{k+1}.
\end{equation}

For \(C\in\cC_r\) with vertex set \(S\), we have
\(U_C=V(G)\setminus N_G[S]\). Thus \(H_C:=G[U_C]=G-N_G[S]\) and
\(h_C=s_{H_C}\). Since \(a\ge\vartheta^{(0)}(H_C)\), the polynomial
\(aQ_{H_C}-h_C^2\) is SOS. It is zero when \(U_C=\varnothing\).

To sum these polynomials, write \(b_k=\sum_{C\in\cC_k}x_C h_C^2\).
The square \(h_C^2\) counts all ordered pairs in \(U_C\) with their
monomial weights, allowing repetitions. The difference \(h_C^2-Q_{H_C}\)
counts precisely the ordered edges of \(F[U_C]\). Appending such an
edge to \(C\) gives each ordered \((r+2)\)-clique exactly once.
Since each weight \(x_C/a\) is SOS, so is the weighted sum
\begin{equation}\label{eq:residual}
  L_r=\frac1a\sum_{C\in\cC_r}x_C(aQ_{H_C}-h_C^2)
      =\left(1-\frac1a\right)b_r-p_{r+2}.
\end{equation}

The local certificates give \(L_r\) at size \(r\). At size one, the
target quadratic satisfies \((tQ_G-s^2)/t=(1-1/t)s p_1-p_2\) since
\(p_1=s\) and \(p_2=s^2-Q_G\).
Set \(P_k=c_k s p_k-p_{k+1}\) with \(c_k=1-k/t>0\) for \(1\le k\le r\).
We descend from \(r\) to \(1\) to show that \(s^{r-k+1}P_k\) is SOS,
which at \(k=1\) gives the required certificate. We use the local sum
\(L_r\) to establish the base case \(k=r\). Each subsequent step uses
only identities for ordered cliques.

To start the induction, we eliminate \(p_{r+2}\) from \eqref{eq:residual}
by counting one-vertex deletions of cliques, then eliminate \(b_r\)
by completing a square. For the first step we sum the vertex-deletion
identity of Baek and Vargas \cite[equation~(7) in the proof of
Lemma~2.2]{BaekVargas} over ordered cliques in the complement, with
weights \(x_C\). For \(k\ge1\) and \(C\in\cC_{k+1}\), write \(C_{-j}\)
for the tuple obtained by deleting its \(j\)-th entry. Then
\begin{equation}\label{eq:count}
  D_k:=s p_{k+1}+k p_{k+2}-(k+1)b_k
  =\sum_{C\in\cC_{k+1}}x_C
    \left(s+k h_C-\sum_{j=1}^{k+1}h_{C_{-j}}\right).
\end{equation}
Indeed, for fixed \(j\), grouping by \(B=C_{-j}\) gives
\(\sum_C x_C h_{C_{-j}}=\sum_B x_B h_B^2=b_k\), and the other terms
follow from \eqref{eq:extend}. A vertex \(v\) adjacent to every entry
of \(C\) has coefficient \(1+k-(k+1)=0\) in parentheses. If \(v\)
is adjacent to all but one entry, only deleting that entry contributes
\(x_v\) to the last sum, again giving zero. This includes \(v\in C\),
when the deleted entry is \(v\) itself. All other vertices have
coefficient one. Thus \(D_k\) has nonnegative coefficients. For any
\(c\in\R\), expanding the squares and using \eqref{eq:extend} gives
\begin{equation}\label{eq:square}
  E_k(c):=b_k-2cs p_{k+1}+c^2s^2p_k
        =\sum_{C\in\cC_k}x_C(h_C-cs)^2.
\end{equation}
Both \(D_k\) and \(E_k(c)\) are therefore SOS.

At \(k=r\), equations \eqref{eq:residual} and \eqref{eq:count}
give \(D_r+rL_r=s p_{r+1}-(1+r/a)b_r\). Multiplying by
\(c_r=a/t\) and then adding \(E_r(c_r)\) from \eqref{eq:square}
cancels the \(b_r\) terms, giving
\[
  c_r sP_r=c_r(D_r+rL_r)+E_r(c_r).
\]
Since \(c_r>0\), this proves that \(sP_r\) is SOS.

For \(1\le k<r\), the relation \(1+k c_{k+1}=(k+1)c_k\) gives
\((D_k+kP_{k+1})/(k+1)=c_k s p_{k+1}-b_k\). Adding \(E_k(c_k)\)
gives the one-step identity
\[
  c_k sP_k=\frac{D_k+kP_{k+1}}{k+1}+E_k(c_k).
\]
Multiply by \(s^{r-k}\). The induction hypothesis gives an SOS
decomposition of \(s^{r-k}P_{k+1}\), and the other terms on the right
are SOS. Dividing by \(c_k>0\) proves that \(s^{r-k+1}P_k\) is SOS.
At \(k=1\), \(t s^rP_1=s^r(tQ_G-s^2)\), as required.

At level zero, each \(aQ_{H_C}-h_C^2\) is a sum of squares of linear
forms in \(x\) plus a quadratic with nonnegative coefficients
\cite[Section~6.1]{GvozdenovicLaurent}. The multipliers of the squares
in \(L_r\) and \(s^{r-k}E_k(c_k)\) are \(x_C/a\) and \(s^{r-k}x_C\),
respectively. Both expand into degree-\(r\) monomials with positive
coefficients. The terms \(s^{r-k}D_k\) also have nonnegative coefficients,
giving the required \(\mathcal Q_{|V(G)|}^{(r)}\) certificate.

At \(r=\alpha(G)\), all remaining graphs are empty, so \(a=0\) and
\eqref{eq:residual} would divide by zero. The right-hand side of
\eqref{eq:main} is \(\alpha(G)\), so by monotonicity it suffices to
prove exactness one level earlier.
If \(\alpha(G)\ge2\) and \(S\in\cS_{\alpha(G)-1}(G)\), two nonadjacent
vertices in \(H=G-N_G[S]\) would extend \(S\) to size \(\alpha(G)+1\).
Thus each nonempty \(H\) is complete, with \(Q_H=s_H^2\) and
\(\vartheta^{(0)}(H)=1\). At least one \(H\) is nonempty since \(S\)
can be chosen inside a maximum stable set. The bound just proved and
\eqref{eq:basic} give exactness at level \(\alpha(G)-1\).
If \(\alpha(G)=1\), \(G\) is complete and level zero is exact.
In either case, multiplying the level-\(\alpha(G)-1\) certificate by \(s\) gives the
required \(\mathcal Q_{|V(G)|}^{(\alpha(G))}\) certificate.
\end{proof}

\section{Conditions for earlier exactness}

As at level \(\alpha(G)-1\), exactness at any \(1\le r<\alpha(G)\)
follows if level zero is exact on each \(G-N_G[S]\) for \(S\in\cS_r(G)\).
Indeed, \eqref{eq:main} then gives
\(\vartheta^{(r)}(G)\le r+\max_{S\in\cS_r(G)}\alpha(G-N_G[S])=\alpha(G)\).
Clique partitions can certify these local equalities.

\begin{corollary}\label{cor:clique-partitions}
Let \(G\) be nonempty and \(0\le r<\alpha(G)\), with
\(\cS_0(G)=\{\varnothing\}\). Suppose that for each \(S\in\cS_r(G)\),
the vertex set of \(H=G-N_G[S]\) can be partitioned into \(\alpha(H)\)
cliques. Then \(\vartheta^{(r)}(G)=\alpha(G)\).
In particular, this holds if all such \(H\) are perfect.
\end{corollary}

\begin{proof}
Let \(C_1,\ldots,C_q\) partition \(V(H)\) into cliques, with \(q\ge1\),
and set \(y_i=\sum_{v\in C_i}x_v\). Then
\[
  qQ_H-s_H^2
  =q\left(Q_H-\sum_{i=1}^q y_i^2\right)
   +\sum_{1\le i<j\le q}(y_i-y_j)^2.
\]
The polynomial in parentheses sums \(2x_ux_v\) over edges \(\{u,v\}\)
between cliques, so \(q\) is feasible at level zero. For \(q=\alpha(H)\),
\eqref{eq:basic} gives \(\vartheta^{(0)}(H)=\alpha(H)\), also true
for the empty graph by convention. The claim now follows from
\eqref{eq:main} for \(r\ge1\) and directly from \(H=G\) for \(r=0\).

If \(H\) is perfect, so is \(\overline H\) by Lov\'asz's perfect
graph theorem \cite{Lovasz}. Thus \(\chi(\overline H)=\omega(\overline H)=\alpha(H)\),
and the color classes of an optimal coloring of \(\overline H\) give the
required cliques of \(H\).
\end{proof}

An edge is \emph{critical} if its deletion increases \(\alpha(G)\), and
\(G\) is \emph{acritical} if it has no critical edge. For acritical \(G\),
Laurent and Vargas \cite[Proposition~5]{LaurentVargas} bounded
\(\vartheta^{(0)}(G-N_G[S])\) by two for every stable set \(S\) of size
\(\alpha(G)-2\). The neighborhood bound then known gave exactness at
this level for \(2\le\alpha(G)\le8\). Theorem~\ref{thm:main} removes
the upper limit, with a clique partition supplying the local bound.

\begin{corollary}\label{cor:acritical}
If \(G\) is acritical and \(\alpha(G)\ge 2\), then
\(\vartheta^{(\alpha(G)-2)}(G)=\alpha(G)\).
\end{corollary}

\begin{proof}
Fix \(S\in\cS_{\alpha(G)-2}(G)\) and let \(H=G-N_G[S]\). Adjoining
a maximum stable set of \(H\) to \(S\) gives \(\alpha(H)\le2\).
If \(\alpha(H)\le1\), then \(H\) is empty or complete and has the required partition.

If \(\alpha(H)=2\), then \(\overline H\) has an edge and no triangle.
Two neighbors \(u,w\) of a vertex \(v\) in \(\overline H\) would thus
form an edge of \(H\). Deleting this edge from \(G\) would make
\(S\cup\{u,v,w\}\) a stable set of size \(\alpha(G)+1\), so the edge
would be critical. Thus \(\overline H\) consists of disjoint edges and isolated
vertices, and a two-coloring gives the two cliques of \(H\)
required by Corollary~\ref{cor:clique-partitions}.
\end{proof}

\section*{Use of generative AI}
We used OpenAI's GPT-6.2 Astra to help develop the proof. We also used it in
drafting and revising the manuscript. The authors take responsibility
for its contents.

\end{document}